\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,booktabs}
\usepackage{microtype}
\usepackage[left=29mm,right=29mm,top=28mm,bottom=28mm,headheight=15pt]{geometry}
\usepackage{xcolor,fancyhdr}
\definecolor{ink}{HTML}{163E60}
\definecolor{ruleblue}{HTML}{BDD0DD}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink,
  pdftitle={Adaptive comparisons for binary heap construction},pdfauthor={Nikita Miropolskiy}]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\begin{document}
\thispagestyle{plain}
\noindent{\small\sffamily\color{ink}PREPRINT \quad v1 \hfill 29 December 2026}\par
\noindent{\color{ruleblue}\rule{\linewidth}{0.7pt}}\par
\vspace{1.2em}
\begin{center}
{\LARGE\bfseries\color{ink} Adaptive comparisons for\\[3pt] binary heap construction\par}
\vspace{12pt}
{\large Nikita Miropolskiy\par}
\vspace{4pt}
{\footnotesize\href{https://orcid.org/0009-0002-7493-5514}{ORCID 0009-0002-7493-5514}}
\end{center}
\begin{abstract}
We give a deterministic algorithm for building a binary max-heap from a
uniform permutation of distinct keys.  Its limiting mean lies between
1.518976305912613 and 1.518976305944523 comparisons per key.  This
improves on Long's algorithm by about 633.57 comparisons per million
keys in the limit.  We pair partially ordered blocks according to their
comparison histories and sometimes compare keys across unfinished
subtrees.  To account for later visits, we charge each block for its
expected future work before selecting the next pairs.  Lean verifies
the bound using a variant of the pairing schedule.  We also formalize
a finite criterion for strict upper bounds that follows from Long's
reduction to perfect trees.
\end{abstract}
\section{The comparison problem}

We count the key comparisons needed to turn a uniform permutation of
\(n\) distinct keys into a complete binary max-heap.  The last level
fills from the left.  Each comparison may depend on all earlier
answers.  The count includes completion of the heap.  Moving a key
and consulting a stored answer are free.

\paragraph{Main result.}
The adaptive construction in Theorem~\ref{thm:app} uses fewer than
\(1.518977\) comparisons per key in the limit.  McDiarmid and Reed~\cite{MR} conjectured that
their rate of \(1.5212879032\ldots\) was optimal.
Long~\cite[Theorem 1]{Long} reduced it to \(1.5196098790\ldots\)
by sometimes leaving two leaves unordered until a later visit.
His optimality result~\cite[Proposition 6]{Long} fixes the merge order,
descent and record updates and allows a choice of two rules.

Our algorithm chooses which blocks to merge.  For example, a comparison
between two unfinished subtrees can decide which of two paths receives
the next key.  The answer also changes the cost of a later visit.
We choose partners from their comparison histories when forming
blocks of up to 511 keys.  Section~\ref{sec:global} accounts for future comparisons
even when the next pairing depends on these histories.

Such choices require conditional probabilities.  Li and
Reed~\cite[Section 2]{LR} identified a conditioning problem in the
analysis of Carlsson and Chen~\cite{CC}.  Here we retain the partial
orders exposed by each descent.  The worst-case bounds
in~\cite{EEK} concern a different objective.

\subsection{The optimum and the adaptive bound}

Write \(C(n)\) for the least possible mean number of comparisons on
size \(n\).  A deterministic comparison program can be chosen separately
for each size.  Such a program is a finite binary decision tree with
input positions at the comparison nodes and labelled output trees at
the leaves.  For every order of the input it must return a heap with
the prescribed shape, using each input position exactly once.
The minimum exists because multiplying an admissible mean by \(n!\)
gives a nonnegative integer, and the set of admissible programs is
nonempty.  In particular \(C(0)=0\).

Long~\cite[Theorem 1 and Section 2]{LongGap} proved that \(C(n)/n\)
converges over all sizes.  We use the part of his perfect-tree
argument that identifies the limsup.  We state it with an explicit
allowance for joins so that a single finite program certifies a
strict upper bound.  Section~\ref{sec:transfer} gives the details.

\begin{theorem}[Perfect sizes and finite witnesses, after Long]\label{thm:finite}
Put \(N_k=2^k-1\), \(a_k=(C(N_k)+2(k+2))/2^k\) and
\(\gamma=\limsup_{n\to\infty}C(n)/n\).  Then \(a_k\) is nonincreasing and
\[
 \gamma=\lim_{k\to\infty}\frac{C(N_k)}{N_k}
       =\inf_{k\ge0}a_k
       =\inf\{c\in\mathbb R\mid
               \exists D\in\mathbb R,\ \forall n,\ C(n)\le cn+D\}.
\]
For every real \(b\), the strict inequality \(\gamma<b\) holds if and
only if there is a perfect tree with \(k\) levels and a correct
program of mean cost \(m\) on this tree such that
\[
                         m+2(k+2)<b\,2^k.
\]
\end{theorem}

\begin{theorem}[Adaptive construction, main result]\label{thm:app}
There is a deterministic heap construction whose comparison count
\(T(n)\) satisfies
\[
 \lim_{n\to\infty}\frac{\mathbb E T(n)}{n}=\rho,\qquad
 1.518976305912613\le\rho\le1.518976305944523.
\]
Consequently \(\gamma\le\rho<1.51898\).  A fixed perfect-block
construction also achieves \(\mathbb E T'(n)\le1.518977n+O(1)\).
\end{theorem}

The interval bounds the rate of the construction.  Its lower endpoint
gives no lower bound on the optimum.  Using Long's enclosure
for his rate \(\beta\)~\cite[Theorem 1]{Long} and subtracting opposite
endpoints, we obtain the saving per million keys in the limit.
\[
\begin{aligned}
  1.519609879019649 &< \beta < 1.519609879019654,\\
  633.573075126 &< 10^6(\beta-\rho) < 633.573107041.
\end{aligned}
\]
Both theorems have unconditional Lean proofs.  Section~\ref{sec:verification}
describes the pairing schedule used to prove Theorem~\ref{thm:app}.

\section{A reduction to perfect trees}
\label{sec:transfer}

For this section the height parameter \(k\) counts full levels.  The
empty tree has zero levels.  In the subsequent description of local
rules we switch to edge height \(h=k-1\) for nonempty perfect trees.

Long~\cite[Section 2]{LongGap} uses the decreasing sequence
\[
 U_k=\frac{C(2^k-1)+2(k+1)}{2^k},
 \qquad a_k=U_k+2^{1-k}.
\]
The added term decreases to zero, so \(a_k\) inherits monotonicity
and the same limit.  The strict witness criterion follows by taking
the infimum and using finite attainment.  We give a direct proof
to keep track of the additive constant in Lemma~\ref{lem:joins}.

\begin{lemma}[Relabelling]\label{lem:relabel}
A comparison program on \(m\) keys can be run on any prescribed set
of \(m\) distinct input positions in a uniform permutation of
\(n\ge m\) keys without changing its mean number of comparisons.
\end{lemma}
\begin{proof}
Fix a bijection onto the selected positions.  For each choice of
the \(m\) ranks there is one placement of those ranks having a given
relative order.  The remaining ranks have \((n-m)!\) placements.
Thus the relative order is uniform.  Relabel every comparison and
every output position by the bijection.  The new program takes
exactly the original path for that relative order.  We apply this
lemma only to fixed positions, before using any comparison information
to regroup blocks.
\end{proof}

\begin{lemma}[Joins]\label{lem:joins}
Suppose a program on a perfect tree of \(k\) levels has mean at most
\(c2^k-2(k+2)\).  Then every perfect tree of \(j\ge k\) levels admits
a program of mean at most \(c2^j-2(j+2)\).  For every \(n\),
\[
                C(n)\le cn+2(k+1)2^{k+1}.
\]
\end{lemma}
\begin{proof}
Given two heaps, compare their roots if both are present, then
compare the greater root with the new key.  If the new key is
smaller, promote the greater root and repeat below it.  This preserves
the shape and the keys, and leaves the root greater than both heaps.
With one child omit the first comparison.  The cost is at most twice
the number of levels of the resulting tree.  At \(j+1\) full levels
the allowance is sufficient since
\[
          2\bigl(c2^j-2(j+2)\bigr)+2(j+1)
                    =c2^{j+1}-2(j+3).
\]
Lemma~\ref{lem:relabel} and linearity of expectation justify the sum.

For a complete tree write \(i\) for a number of full levels with
possibly one further level occupied from the left.  If \(i\le k\),
bottom-up sifting costs at most \(2(k+1)2^{k+1}\).  Otherwise one
child is perfect with \(i-1\) or \(i\) levels, and the other has
\(i-1\) full levels with at most one more partially occupied.
Apply the perfect bound to the first child and the complete bound
inductively to the other.  If the perfect child has \(j\) levels,
its bound is \(c\) times its size plus \(c-2(j+2)\).  The extra \(c\)
pays for the new root in the linear term and \(2(j+2)\ge 2(i+1)\)
covers the sift.  The additive constant is used only once.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:finite}]
Take \(c=a_k\) and an optimal program at size \(N_k\).
Lemma~\ref{lem:joins} implies \(a_{k+1}\le a_k\).
The sequence is nonnegative.  Its limit equals that of
\(C(N_k)/N_k\) because \(2(k+2)/2^k\) tends to zero and
\(N_k/2^k\) tends to one.  The latter limit is at most \(\gamma\).
Conversely the complete-tree bound gives an achievable slope \(a_k\)
for every \(k\).  Every achievable slope is at least \(\gamma\).
These inequalities give all the equalities.  Finally the infimum of
the \(a_k\) is strictly below \(b\) exactly when some \(a_k<b\).
Attainment of the finite minimum gives the program in the statement.
\end{proof}

Li and Reed~\cite[Section 1]{LR} observed that an asymptotic upper
bound on perfect sizes transfers to every size.  We use the
decomposition into maximal perfect subtrees in Long~\cite[Section 2]{LongGap}.

\begin{lemma}[A single algorithm for every size]\label{lem:all}
Suppose a family of perfect-tree programs has mean \(r m+o(m)\)
on perfect sizes \(m\).  There is a complete-tree construction
with mean \(r n+o(n)\) on the full sequence of sizes.
\end{lemma}
\begin{proof}
Stop at each maximal perfect subtree and apply the corresponding
program.  Return along the path of nonperfect vertices, sifting
at each such vertex.  This path has length \(O(\log(n+1))\), so
the sifts cost \(O(\log^2(n+1))\).  The perfect components occupy
\(n-O(\log(n+1))\) positions.  For fixed \(\epsilon>0\), the absolute
error on every sufficiently large component is at most \(\epsilon\)
times its size.  The remaining components contribute a bounded error
each, and there are \(O(\log(n+1))\) components in all.  Apply
Lemma~\ref{lem:relabel}, divide by \(n\) and let \(\epsilon\)
decrease to zero.
\end{proof}
\section{Local orders and visits}
\label{sec:local-orders}

A perfect block of height \(h\) has \(M_h=2^{h+1}-1\) keys.  Height
counts edges.  We order keys from largest to smallest and construct a
max-heap.  A mark records comparisons that are still useful.  Some
marks also indicate work that can be postponed until a later visit.
We first specify the law of one visit and then use it to describe the
construction of the initial blocks.

\subsection{The rank invariant}

Condition on the full comparison transcript, keeping track of the
identity of each key as it moves.  An edge \(a>b\) records that \(a\)
is larger than \(b\).  All orders described below include the transitive
consequences of their edges.  The invariant is that the order of the
active keys is \emph{exactly} the order described by the marks and any
stated ancestor constraints.  In particular, when two groups are
described as disjoint, no comparison in the transcript imposes an
additional inequality between them.

\begin{lemma}[Conditional shuffle]
\label{lem:local-shuffle}
Given a transcript on a uniform random permutation of distinct keys,
the order is uniform on its linear extensions.  In a disjoint union of
orders, the internal extensions and the word of group labels in their
interleaving are mutually independent and uniform.  For two such groups
of sizes \(a,b\), the first group's maximum wins with probability
\(a/(a+b)\).  After deleting this winning maximum, the remaining groups
interleave uniformly with sizes \(a-1,b\).
\end{lemma}

\begin{proof}
Every total order consistent with the recorded outcomes follows the
same decisions, including moves chosen from the marks.  Each such
order has the same prior probability.  Given one extension of each
group, every shuffle of the group labels gives a distinct extension
of the union.  The number of shuffles is independent of the chosen
extensions.  Conditioning on the first label and then deleting it
gives the last assertion.
\end{proof}

The lemma applies below a fixed dominant key, or below a chain of such
keys, by first deleting that chain.  A singleton free of the remaining
constraints occupies a uniform insertion slot.  Throughout the local
proofs we check that a discarded comparison either involves a displaced
dominant key or follows from the new order.  This check permits repeated
use of Lemma~\ref{lem:local-shuffle} after a change of marks.

\subsection{Ordinary descent}

A regular block has a root \(r\) known to dominate all its other keys.
In state \(U\) the two child blocks are disjoint below \(r\).
In state \(D\) there is also an edge from the larger child root to the
smaller one.  We call the identity of the larger child the
\emph{direction}.  A singleton requires no mark.

A visit supplies a key \(x\).  We distinguish two conditional laws.
In \(H\), \(x>r\).  The incoming key remains available to the caller,
and the block keeps its keys, possibly with new marks.
In \(L\), \(x<r\) and \(x\) is otherwise free among the remaining
keys.  The old root \(r\) goes to the caller and the block absorbs
\(x\).  A kernel specifies the mean number of comparisons and the
distribution of the marked output, including any deferred work.
We add and scale these two quantities componentwise.

The ordinary rule is the bottom-up descent and ascent of McDiarmid
and Reed~\cite{MR}, retaining directions.  At a node of size
\(n=2m+1\), expose the larger child root \(a\), paying one comparison
in \(U\) and none in \(D\).  In \(U\) either child wins with probability
\(1/2\), even if their marks differ.  Visit the winning child with
\(x\).  If it keeps its keys, compare \(x\) with \(r\).  If it absorbs
\(x\), move its former root \(a\) to the root slot.  At a leaf the
comparison with the leaf key implements the visit directly.

For \(H\) the child receives \(H\), the test against \(r\) succeeds,
and the parent keeps the direction.  For \(L\), one of the \(n\) slots
below \(r\) exceeds \(a\).  On this slot the child receives \(H\) and
the test against \(r\) fails.  The new root \(x\) dominates both
children, and the direction is retained.  In the other \(n-1\) slots
the child receives \(L\).  Indeed, on deleting \(a\), the remainder of
its block, the singleton \(x\), and the other child are disjoint.
After this call the old comparison between the child roots is an
ancestor relation through \(a\).  The two updated child sets have no
cross relation.  With a regular return the new mark is \(U\), whose
direction is again fair conditional even on which child just received
the visit and on its internal transcript.

A \emph{vacant fill} supplies a free key to a block whose root slot
is empty.  In ordinary descent this amounts to a low call below a
fictitious dominant root, omitting the last test against that root if
it is reached.  The price is the low price less \(1/n\), with the
same output marks.  The fill reports whether the supplied key became
the maximum.  We specify below which other marks admit this operation.

\subsection{Deferring a comparison}

Write \(u,d\) for the triple states \(U,D\).  Ordinary descent in
a triple costs \(2+\mathbf{1}_{u}\) on \(H\) and
\(4/3+\mathbf{1}_{u}\) on \(L\), where the indicator refers to the
input mark.  The high output is \(d\).  The low output is \(d\) with
probability \(1/3\) and \(u\) otherwise.  These probabilities follow
by placing \(x\) among the two leaves.

On a visit to \(u\) we can start with Long's delayed
test~\cite[Section 2.2]{Long}.  Name the leaves
\(a,z\) in physical order.  Compare \(x\) with \(a\), testing it
against \(r\) only if it wins.  On \(H\) the two tests succeed and the
mark remains \(u\).  On \(L\) the three keys \(a,z,x\) are free below
\(r\).  The mean price is \(3/2\).  Long finishes the triple
here.  We defer the comparison that would determine its maximum.
The old root goes to the caller.
Put \(z\) in the root slot and record the order of \(a,x\) in the leaf
slots.  The only edge remaining among these three keys is the one
between \(a\) and \(x\).

More generally, a return of type \(G\) consists of a free key \(z\)
in the root slot and two regular children whose roots are ordered.
There is no internal constraint on \(z\).  The direction in this
representation describes the children only.  When the winning child
in ordinary descent returns \(G\), promote its old maximum as usual
and mark the parent \(Q\), recording the location of \(G\).
The new root dominates both children.  Below it the \(G\) child
and its regular sibling are disjoint by the same deletion of \(a\)
as in ordinary descent.

\begin{lemma}[The deferred return]
\label{lem:local-deferred}
Suppose a \(Q\) block has children of size \(m\).
Let \(T\) be the ordered skeleton of the \(G\) child after removing
its free key \(z\).  Denote by \(F_T\) the mean price of a vacant
fill of \(T\) with a free key and by \(H_T\) the mean high price
with a root present.  The high visit costs \(H_T+1\) and retains
\(Q\).  The low visit costs
\[
                  F_T+1+\frac{1}{2m}
\]
and returns \(G\) with free key \(z\).  Its ordered children are the
filled child and the original sibling, with each winning orientation
having probability \(1/2\) independently of the fill transcript.
\end{lemma}

\begin{proof}
Set \(z\) aside, fill \(T\) with \(x\), and compare the resulting
root with the sibling root.  Test \(x\) against the current root
\(r\) only when \(x\) became the filled root and won the sibling test.
On \(H\) the fill costs \(H_T-1\) and the two further tests succeed.
Restore \(z\).  The tests with the sibling and \(r\) involve a key
above the entire old block, so the new internal information is confined
to \(T\).

On \(L\) delete \(r\) and temporarily project out \(z\).
The remaining groups are \(T\), of size \(m-1\), the sibling of
size \(m\), and the free \(x\).  Conditional on any fill transcript
the updated group and the sibling are disjoint, each of size \(m\).
This gives the fair orientation.  The final test against \(r\)
occurs exactly when \(x\) is the greatest of the \(2m\) keys in this
projection.  Its unconditional probability is \(1/(2m)\), and its
outcome is implied by \(L\).  No test involved \(z\), which can
therefore be reinserted in a uniform slot even after the child roots
have been ordered.  This is the asserted \(G\) return.
\end{proof}

We enable the delayed triple rule in ordinary fills starting at
height four.  A descent inherits the setting of its caller, with
explicit choices for the held groups below.  When processing a
\(Q\) of height \(h\), the fill of its \(G\) child enables the rule
precisely for \(h\geq4\).  A directed triple always uses ordinary
descent.  The delayed rule for \(u\) is used only with its root
present.

At height five we resolve any outgoing \(G\) immediately.  Fill its
ordered skeleton with its own free key, with delay enabled.
Lemma~\ref{lem:local-deferred} shows that this is a fresh vacant
fill even after conditioning on the observed order of the children.
The skeleton starts with a known direction, so the fill can leave
\(Q\) but cannot emit another \(G\) at its root.  No \(G\) passes
from height five to its parent.

At final completion, a \(Q\) fills its \(G\) child with the free key
using the same delay convention and then completes both children.
The parent already dominates their union.  There is no need to
compare their roots.  A regular block without a deferred child
simply completes both children.  The recorded order of child maxima
does not bias either internal extension, by
Lemma~\ref{lem:local-shuffle}.

\subsection{A comparison across the two children}

Suppose a regular child of size \(m\) has a known second key.  Remove
its root and call the remaining \(m-1\) keys its \emph{open group}.
We use this operation on directed children and on the guarded children
defined below.  Write \(K\) for the kernel of filling this vacancy
conditional on the incoming key losing to the open maximum.  Write
\(J\) for the corresponding kernel conditional on winning.
For these children,
\begin{equation}
\label{eq:local-open}
 K=\frac{mL-H}{m-1},\qquad
 P_J=P_H,\qquad c_J=c_H-1 ,
\end{equation}
where \(P\) and \(c\) denote the output mark law and the mean price.
Indeed, one of the \(m\) low slots exceeds the second key.  On this
slot the tests and the resulting marks agree with \(H\), after
identifying the two resulting root positions.  Vacating the root
saves the last test on this slot alone.  This proves the identities
for \(D\).  The proof for a guarded child follows inductively from
the next lemma.  The restriction on the input matters.  At a \(Q\)
root the uppermost low slot can return \(G\), whereas \(H\) retains
\(Q\).

In a guarded block the root \(r\) dominates a key \(s\), called the
guard.  One physical child consists of \(s\) over an open group
\(P\) of size \(m-1\) with known maximum \(p\).  The other child
is a regular block of size \(m\) with maximum \(q\).  The guard
dominates both groups.  Their only additional relation is \(p>q\)
in \(E_0\), and \(q>p\) in \(E_1\), including the transitive
consequences of this comparison.  Place the guard on the left in
\(E_0\) and on the right in \(E_1\).  The root \(r\) may be vacant
at formation.

\begin{lemma}[Guarded comparison]
\label{lem:guard}
Let two regular children of equal size \(m\) have roots \(a,b\).
Suppose the maximum \(p\) under \(a\) is available or is exposed
on the ordinary path when \(a>b\).  Assume the two open groups
admit the operations in \eqref{eq:local-open}.  Conditional on
\(a>b\), one extra comparison of \(p,b\) yields \(E_0\) with
probability \((m-1)/(2m-1)\) and \(E_1\) with probability
\(m/(2m-1)\).  In the second case exchange the two child roots
alone.  The assertion holds at formation and with a common root
already present.

Put \(n=2m+1\).  In \(E_i\), an \(L\) visit has the following
three events, with prices expressed in terms of the open child.
\[
\begin{array}{llll}
\toprule
\text{Event} & \text{Probability} & \text{Mean price} & \text{Output}\\
\midrule
x<p & \dfrac{n-2}{n}\left(1-\dfrac{i}{m}\right)
    & c_K & D\\[4pt]
p<x<q & \dfrac{n-2}{n}\dfrac{i}{m}
    & c_J+1 & D\\[4pt]
x>\max(p,q) & \dfrac{2}{n}
    & c_J+i+\dfrac32 & E_i\\
\bottomrule
\end{array}
\]
In both directed outputs the left child wins.  An \(H\) visit
costs \(c_J+i+2\) and retains \(E_i\).  A vacant fill has the
low output law and saves \(1/n\) in mean price.
\end{lemma}

\begin{proof}
Delete \(a\) after its win.  The group of size \(m-1\) formerly
under \(a\) and the entire group of size \(m\) rooted at \(b\)
interleave uniformly.  The comparison of their maxima gives the
stated probabilities.  If \(p>b\), keep \(a\) over its own group.
If \(b>p\), put \(b\) over the former lower group of \(a\) and put
\(a\) over the former lower group of \(b\).  The old domination by
\(b\) of this last group is precisely the relation retained by
\(E_1\).  The previous domination by \(a\) of its own group follows
through \(b\).  Thus every old edge is accounted for in either case.
The shuffle argument is unchanged by conditioning on exposed internal
marks used to decide whether to make the extra test.

For a visit, fill the vacancy under \(s\) with \(x\).  If \(x<p\),
promote \(s\) and leave \(p\) over the updated group.  The order of
\(p,q\) is now the direction at the root.  In \(E_0\), deletion of
\(p\) separates the remaining open group from the sibling.  In
\(E_1\), first delete \(q\) and then delete \(p\) within its own
group.  Both give the conditional kernel \(K\).

If \(x>p\), the vacant fill has made \(x\) the open side's maximum.
In \(E_1\) compare \(x\) with \(q\).  If \(x<q\), promote \(s\)
and put \(x\) above \(P\).  The old inequality \(q>p\) follows
from \(q>x>p\).  In all remaining cases \(x\) exceeds both maxima.
Test it against \(s\) and, on success, against \(r\) if present.
On a low input the larger of \(x,s\) becomes the root and the other
becomes the guard.  On a high input restore \(s\) and leave \(r\)
at the root.  All new tests in these cases are implied by the two
dominant keys and the retained guard relation, together with the
outgoing maximum.

There are two slots below \(r\) that exceed both \(p,q\).
Exactly one also exceeds \(s\).  In \(E_1\), conditional on
\(x<q\), delete \(q\).  The two remaining groups each have size
\(m-1\).  Projecting onto \(P\) and \(x\) gives probability \(1/m\)
that \(x>p\).  These counts give the table and the prices, including
the omitted root test on a vacant fill.  The uppermost low slot has
the same price and mark law as \(H\).  This establishes
\eqref{eq:local-open} for a guarded child by induction on height.
\end{proof}

For a designated pair at formation we compare the two roots first.
If the right root wins, we use ordinary descent.  On a left win
we use Lemma~\ref{lem:guard}.  The comparison exposing the direction
under the left root, when required, is also made by ordinary descent.
The one additional comparison is charged only on the selected left
win.  All kernels above specify the entire conditional output law,
so their identities also hold when the same subsequent word of
visits and completion is appended to both sides.

\section{Building the blocks through 63 keys}
\label{sec:lower-construction}

All proportions in this section refer to limiting inventories.
We give the finite selection rules as well.  A block moves with its
internal marks.  Forming a perfect parent uses the free key at the
parent position, except where a key is explicitly held back.

\subsection{Sevens and held pairs}

Make the two triples of a seven by ordinary vacant fills and then
fill the seven by ordinary descent.  Delay is disabled.  Each triple
costs two and has mark \(d\) with probability \(1/3\).  The winning
triple in the final fill receives \(H\) with probability \(1/7\)
and \(L\) otherwise.  Its direction initially costs \(2/3\) in
expectation.  The price of a seven is therefore
\[
 4+1+\frac23+\frac17\,2+\frac67\,\frac43=\frac{149}{21}.
\]
For \(D\) list the winning child first.  For \(U\) list \(u\) before
\(d\) when they differ.  The triple laws give the following types.
\[
\begin{array}{c|ccccc}
\text{Type} & 0&1&2&3&4\\
\hline
\text{Mark} & \mathtt{Ddu}&\mathtt{Ddd}&\mathtt{Uuu}&
              \mathtt{Uud}&\mathtt{Udd}\\
\text{Probability} & 2/21&1/21&8/21&8/21&2/21
\end{array}
\]

For \(N\) pairs of sevens, form as many pairs of types \((0,3)\)
as possible up to \(\lfloor 999\cdot4N/21000\rfloor\).
Sort the remaining sevens by type and pair consecutive entries.
Compare the roots in every pair.  Hold the pairs of type \((2,2)\)
up to a maximum of \(N/2\), leaving their fifteenth key free.
Fill all other fifteens by ordinary descent without delay, using
the direction already recorded.  Per eventual block of 31 keys the
pair counts are
\[
\begin{array}{c|rrrrrr}
\text{Pair} &(0,3)&(0,0)&(1,1)&(2,2)&(3,3)&(4,4)\\
\hline
21000\times\text{count} &7992&4&2000&16000&12004&4000 .
\end{array}
\]
In particular the number held per such block tends to \(16/21\).
The factor \(999/1000\) in the quota leaves a strict margin below
the supply of type 0.

For a ready fifteen with child types \(i,j\), use the code
\(25+5i+j\) for \(D\), winner first, and \(5i+j\) for \(U\),
with \(i\leq j\).  Match the held groups to ready fifteens in
increasing order of code, moving codes 18 and 13 to the end in that
order.  Each held group gets one partner.  Among the remaining
fifteens make as many \((13,18)\) pairs as possible, then pair
consecutive codes in sorted order.  These remaining pairs receive
ordinary vacant fills with delay enabled.

For clarity, the inventory at this step can be computed by taking
each nonheld entry in the preceding table, orienting its two sevens
with equal probabilities and applying a directed vacant fill of
size 15.  In that fill the winning seven receives \(H\) with
probability \(1/15\) and \(L\) otherwise.  The resulting ready counts
of codes 13 and 18 per block of 31 are \(9998/39375\) and
\(3667/13125\), respectively.  The total ready count is \(26/21\).
After the held groups have been matched, the only positive limiting
counts are \(9998/39375\) of code 13 and \(8752/39375\) of code 18.

\subsection{Inserting two free keys}

Let \(T\) be a held group of fourteen with maximum \(t\).
Its partner has root \(u\) above a group \(V\) of fourteen.
Write \(x\) for the held key and \(y\) for the key at the new
31-key root.  Set \(y\) aside until the last vacant fill.
Compare \(t,u\), whose win probabilities are \(14/29,15/29\).

Suppose first that \(t>u\).  Insert \(x\) into \(T\) without delay,
using the following change in test order.  The winning seven consists
of \(t\) above six keys.  Let \(b\) be the root of the other seven.
If \(x\) beats the six, compare it with \(b\) before testing it against
\(t\).  When \(x<b\), omit the test against \(t\).  For \(x<t\),
place the filled fifteen headed by \(t\) on the left and the partner
on the right, with direction \(D\).  For \(x>t\), put \(x\) above
\(T\) as the guard of \(E_0\), retaining \(t>u\).
The conditional probabilities of the two cases are \(29/30\)
and \(1/30\), respectively.

\begin{lemma}[Early comparison]
\label{lem:local-early}
Relative to ordinary test order on the \(t>u\) branch, the change
saves \(1/58\) comparisons in expectation per held pair, including
the probability of that branch.  After the insertion of \(y\) the
marks and keys agree pointwise in the two procedures.
\end{lemma}

\begin{proof}
Only the case where \(x\) beats all six keys under \(t\) can differ.
If \(x<t\), the insertion of \(y\) must visit the side headed by
\(t\).  Under ordinary test order that visit exposes the direction
between \(x\) and \(b\).  The early comparison provides exactly this
direction and saves the test against \(t\) precisely when \(x<b\).
If \(x>t\), the additional comparison against \(b\) costs one and
is implied by \(x>t>b\).  In all cases the remaining operations agree.

Conditional on \(t>u\) and \(x<t\), project out the partner fifteen
and delete \(t\).  The probability that \(x\) beats the six yet
loses to \(b\) is \(1/7-1/14\).  Hence the saving is
\[
 \frac{14}{29}\left[
 \frac{29}{30}\left(\frac17-\frac1{14}\right)-\frac1{30}
 \right]=\frac1{58}.
\]
\end{proof}

Now suppose \(u>t\).  The two groups \(T,V\) interleave freely
below \(u\).  For a partner of code 18 leave its direction unexposed
and insert \(x\) into \(T\) with delay enabled.  Otherwise expose
the direction in \(V\), paying one if unknown, and let \(j\) be the
winning seven's type.  Insert \(x\) into \(T\) if \(j=2\) and
into \(V\) otherwise.  Enable delay precisely for \(j\in\{2,3\}\).
Put the chosen group on the right, with maximum \(p\), and put
\(u\) over the other group on the left.  Both choices use only
internal information and hence leave the shuffle law unchanged.

If \(x<p\), the right side receives the conditional open fill \(K\)
with the chosen delay setting.  If \(x>p\), use \(J\) and compare
\(x\) with \(u\).  The resulting 31-key skeleton has mark \(D\)
for \(x<u\) and \(E_1\) for \(x>u\), in the latter case with
guard \(x\) and retained inequality \(u>p\).
The old domination by \(u\) of both groups is thus accounted for
in either placement.  Including the probability that \(u>t\),
the three masses are
\[
\begin{array}{c|ccc}
 & x<p & p<x<u & x>u\\
\hline
\text{Mass} & 14/30 & 1/30 & 15/(29\cdot30).
\end{array}
\]
Indeed, given \(u>t\), the chance of \(x>u\) is \(1/30\).
Below \(u\) there are fifteen equally likely slots for \(x\)
relative to the chosen fourteen.

In all branches fill the final root with \(y\), with delay enabled.
No comparison has involved \(y\).  For computing the joint cost and
output law of the two insertions one may use ordinary order on the
\(t>u\) branch and subtract the unconditional saving in
Lemma~\ref{lem:local-early}.  It is essential here that the equality
of outputs is applied after both insertions.

\subsection{Selecting pairs of 31-key blocks}

For later selection we encode a marked tree by a word with one letter
per nonleaf.  A triple contributes \(\mathtt u\) or \(\mathtt d\).
At greater heights prefix the two child words by
\(\mathtt U,\mathtt D,\mathtt Q,\mathtt A,\mathtt B\) for
\(U,D,Q,E_0,E_1\), respectively.  For \(U\) put the lexicographically
larger word first, using the alphabet
\(\mathtt A<\mathtt B<\mathtt D<\mathtt Q<\mathtt U<\mathtt d<\mathtt u\).
For \(D\) put the winner first, for \(Q\) put the \(G\) child
first, and for either guard put the open side first.
Encode the ordered skeleton of \(G\) as directed, with the designation
of its free key supplied by the parent.

Choose as left candidates the words beginning with
\(\mathtt{DUUuuUuu}\).  Right candidates begin with
\(\mathtt{DDDd}\), \(\mathtt{ADDd}\) or \(\mathtt{BDDd}\).
These conditions give a known direction under the left root and a
known second key on the right, including the case of a nested guard.

Here is the finite pairing convention.  From two disjoint classes of
sizes \(a,b\) take \(p=\min(a,b)\) from each.  When \(p>0\),
use sorted words within each class.  In the class of size \(a\),
if the cumulative count changes from \(s\) to \(s'\), take
\(\lfloor ps'/a\rfloor-\lfloor ps/a\rfloor\) copies of that word.
Use the same rule with \(b\) on the other side.  For selected
multiplicities \(a_i,b_j\), form \(\lfloor a_i b_j/p\rfloor\)
pairs of types \((i,j)\) and match the remaining selected copies
in order.  For the \(R>0\) unselected blocks with counts \(r_i\)
form \(\lfloor r_i r_j/R\rfloor\) pairs for \(i<j\) and
\(\lfloor r_i^2/(2R)\rfloor\) equal pairs for each \(i\).
Pair remaining copies in sorted order.  The row sums before flooring
use precisely the available multiplicities, counting equal pairs
twice.  The alphabet at fixed height is finite, so rounding affects
only a bounded number of pairs.  This gives the product of the two
conditional laws on selected pairs and the symmetrised product of
the residual law with itself on ordinary pairs.

Apply the guarded comparison of Lemma~\ref{lem:guard} to the selected
pairs, with delay enabled.  The two guard probabilities conditional
on a left win are \(30/61\) and \(31/61\).  Use ordinary descent
with delay enabled for every other pair.  This completes the
formation of the 63-key blocks.

\begin{proposition}[Lower inventory]
\label{prop:local-inventory}
The limiting left and right fractions at size 31 are
\(64/9765\) and \(2/315\), respectively.  The mean construction
charges per output block, before external visits or completion, are
\[
 B_{31}=\frac{8679843293}{212388750},
 \qquad
 B_{63}=\frac{10169638651601}{116601423750}.
\]
\end{proposition}

\begin{proof}
We give the finite calculation, with all counts normalised per
output block.  Start the 31-key charge at
\(4(149/21)+2\) for four sevens and the two root comparisons in
the pairs of sevens.  For each nonheld pair add its count times
the directed vacant fill price of a fifteen.  Use the resulting
code counts to match the held groups as above.  For each matched
pair charge the comparison of \(t,u\), the open fills, any direction
and root tests and the final vacant fill, weighted by the stated
branch masses.  Subtract \((16/21)/58\) for the early comparison.
The remaining ordinary fills are on code pairs \((13,18)\)
and \((13,13)\) with counts \(8752/39375\) and \(623/39375\).
Accumulate the output marks with the same weights.  As intermediate
values the mark totals are
\[
\begin{array}{c|ccccc}
 & U & D & Q & E_0 & E_1\\
\hline
31 & 614/651 & 77/1395 & 0 & 32/40455 & 16/18879\\
63 & 19406/19845 & 29/1323 & 0 & 8/80703 & 124/1210545 .
\end{array}
\]
Summing the 31-key law on the two specified prefix sets gives the
fractions in the statement.  In particular the left supply is
strictly larger.  For the 63-key row start with \(2B_{31}\).
Writing \(b=2/315\), give weight \(2b\) to the guarded pair law
and \(1-2b\) to the ordinary residual pair law.  In both cases
charge the child root comparison once.  For a selected pair add the
extra test on a left win and use the two conditional guard weights
above.  Adding the respective vacant fill prices gives \(B_{63}\).
All these operations on the finite laws use only rational arithmetic.
\end{proof}
\section{Selection and the limiting comparison count}
\label{sec:global}

We give the remaining choices of the algorithm on a perfect input of
height \(K\geq8\).  The calculation separates the price of changing
a merge from the price of changing a later visit.  A later visit can
itself occur while a larger block is being built.  We account for
this possibility before averaging over the inventory of larger blocks.

\subsection{The remaining layers of the algorithm}
\label{sec:global-policy}

Use the 63-key blocks of Proposition~\ref{prop:local-inventory}.
At each of the next three layers we pair whole blocks, moving their
marks with them and leaving the new root keys untouched until the
merges.  An ordinary merge compares the two roots and performs the
ordinary vacant fill.  A designated pair instead uses the guarded
comparison of Lemma~\ref{lem:guard} on a left win.  Delay remains
enabled on descent, with the conventions of
Section~\ref{sec:local-orders}.  We also allow a block to be
\emph{reserved} for a decision on its first subsequent visit.
The reservation is a flag separate from the word encoding the marks.

At height five define a 31-key child to be of class \(R\) if its word
begins with \(\mathtt{DDDd},\mathtt{ADDd}\) or \(\mathtt{BDDd}\).
Reserve every \(U\) block with at least one such child.  Write \(T\)
for the remaining \(U\) blocks.  Use the following scores for sevens,
assigning \(+\infty\) to unlisted words.
\[
\begin{array}{c|ccccc}
\text{Word}&\mathtt{Uuu}&\mathtt{Qdu}&\mathtt{Uud}&
              \mathtt{Qdd}&\mathtt{Udd}\\ \hline
\text{Score}&0&1&2&3&4 .
\end{array}
\]
A block in \(T\) has score equal to the sum on its eight sevens if
both 31-key roots and all four 15-key roots are \(U\).  Otherwise
its score is infinite.  Write \(X,Z\) for the classes of score at
most eight and exactly nine, respectively.  Let \(Y\) consist of
the 63-key words beginning with \(\mathtt{DDDD}\).

At height six the left and right candidates for a designated pair
are \(X\) and \(Y\).  Use as many pairs as possible.  In each class
select proportionally by full word, using the differences of cumulative
floors in Section~\ref{sec:lower-construction}.  Pair the two selected
lists in sorted order.  Put the unused members of \(X\) together with
\(Z\) in a left pool \(\mathcal L_5\), and set
\(\mathcal W_5=T\setminus(X\cup Z)\).  These pools supply ordinary
merges.  Only the pairing \emph{within} \(\mathcal W_5\) needs the
unordered product quotas of Section~\ref{sec:lower-construction}.

More generally, to form height \(k\), \(6\leq k\leq8\), make the
designated pairs first.  For \(k>6\) their two candidate classes are
specified by the preceding layer.  Use the same proportional samples
and sorted matching.  In each of the two remaining pools pair
internally, using consecutive sorted words except for the product
quotas just specified.  In either pool set aside a last odd item
before pairing, or an unmatched residual item for the product quotas.
Classify the outputs of these ordinary merges as follows.
\begin{enumerate}
\item From the left pool retain the \(U\) outputs as left candidates
at the next layer.  The unused portion after that selection forms
\(\mathcal L_k\).
\item From \(\mathcal W_{k-1}\) retain the \(D\) outputs as right
candidates at the next layer.  A \(U\) output has one untouched
\(U\) child and one child that received \(L\).  If this last child
now has mark \(D\), reserve the output.  All other \(U\) outputs of
this pool form \(\mathcal W_k\).
\end{enumerate}
All inputs outside these lists, including odd items and unused right
candidates, are paired ordinarily, with no future eligibility for
their outputs.  One may sort them by class and word, placing odd
items first.  Every designated output, even on a right win, and every
reserved output likewise loses all eligibility at higher layers.
Existing flags within a block are always carried along.  After
height eight all merges are ordinary.  At the end complete all
deferred groups from the top down.

On the first visit to a reserved block, clear its flag and expose
the larger child root \(a\), writing \(b\) for the other root.
The following tests specify when to use Lemma~\ref{lem:guard}
with the common root present.  Put the winning side first by
exchanging the two entire child blocks if needed.  If no extra
comparison is prescribed, continue the ordinary visit with the
directions already exposed.
\begin{itemize}
\item At height five require the losing child to be in \(R\) and
the winner to have mark \(U\) or \(D\).  Expose the winning fifteen
under \(a\).  Require its root to be \(U\) and the sum of its two
seven-key scores to be at most seven.
\item At heights six through eight require the untouched child to
win.  At height six expose its winning 31-key child \(P\).  If the
loser's word begins with \(\mathtt{DDDDd}\), require the root of
\(P\) to be \(U\).  For prefix \(\mathtt{DDDDu}\), require that
root and both its 15-key child roots to be \(U\).  Reject all
other prefixes.  At heights seven and eight there is no further
condition.
\end{itemize}
Both \(L\) and \(H\) count as visits.  An unused flag expires
without cost.  The exposures above are required by ordinary descent
on the same path.  At heights seven and eight expose the direction under the
untouched winner as part of the ordinary descent.  When the filter
accepts, the winner thus has a known direction, and the loser has either a known direction
or a guard with known second key.  Thus the open-group hypotheses
of Lemma~\ref{lem:guard} hold.

\subsection{Ordinary continuation and regrouping}

For a marked block \(S\) let \(C(S,w)\) be the mean price of the
word \(w\) of visits followed by completion, starting from \(S\).
In particular \(C(S,\varnothing)\) is the completion price.
Take a fixed height-\(j\) position under ordinary ancestors in a
perfect tree of height \(K\).  Write \(\pi_{j,K}\) for its visit-word
law, excluding the fill that forms the block.  Start at height \(K\)
with the empty word.  At an ancestor of height \(h\), prepend \(L\)
for its fill and start with a fair bit indicating whether the
selected child is on the path to the fixed position.  Read the word
from left to right.
\begin{itemize}
\item On \(H\), or with probability \(1/M_h\) on \(L\), pass \(H\)
to the selected child and keep the bit.
\item Otherwise pass \(L\) to the selected child and redraw the
bit fairly, regardless of its previous value.
\end{itemize}
Keep a letter only when the bit before the step selected the child
on the path.  The retained word is the input at the next height.
By Lemma~\ref{lem:local-shuffle} and ordinary descent, the probabilities
use only the two sizes.  In the second case the old comparison becomes
an ancestor relation and the next direction is fair even conditional
on the child transcript.  No \(G\) returns from height five.
Consequently the recursion holds for arbitrary initial marks within
the blocks, including flags.  The code \texttt{bound.order} implements
a truncated version of this recursion.

Define the continuation price
\begin{equation}
\label{eq:global-potential}
 \Phi_{j,K}(S)=\sum_w\pi_{j,K}(w)C(S,w).
\end{equation}
This is the price under ordinary future ancestors, evaluated at
the time the block is available.

\begin{lemma}[Regrouping]
\label{lem:global-regroup}
Condition on the history just before an ordinary merge of two
height-\(j\) inputs \(A,B\).  Let \(c\) be the fill cost including
the comparison of their roots, and \(S\) the output before any
new reservation at its root.  For a constant \(a_{j+1,K}\)
independent of both inputs,
\begin{equation}
\label{eq:global-regroup}
 \mathbb E[c+\Phi_{j+1,K}(S)\mid\text{history}]
 =a_{j+1,K}+\Phi_{j,K}(A)+\Phi_{j,K}(B).
\end{equation}
\end{lemma}
\begin{proof}
Simulate the fill and the external word together.  The charge at
the parent alone has a law given by the top routing process, omitting
the vacant root test at formation.  Its mean is \(a_{j+1,K}\).
Each child receives a word with marginal \(\pi_{j,K}\), including
any visit made during the fill.  Conditional on its letters its
internal computation has the stated kernels by the shuffle law.
At completion each child is finished once.  Adding the two marginal
prices proves the assertion without independence of the two words.
\end{proof}

Sum \eqref{eq:global-regroup} over the actual pairs chosen at a
layer.  Every input price occurs once.  For a designated pair add
the difference from the ordinary expectation for those same inputs.
For a new reservation add the marked price minus the unmarked price
of that output.  Take expectations and continue to the next layer.
The intermediate prices cancel, and at height \(K\) only completion
remains.  This argument allows later grouping to depend on earlier
outcomes.  In particular it requires no counterfactual agreement of
the later inventories.  It also avoids an assumption that a displayed
code determines all outstanding flags within an ineligible block.

\subsection{The ordinary part of the mean}

Let \(\mu_5\) be the 63-key law in Proposition~\ref{prop:local-inventory}
before adding flags.  Set
\begin{equation}
\label{eq:global-base}
\begin{split}
 R_K={}&\frac{B_{63}+\mathbb E_{\mu_5}\Phi_{5,K}}{64}\\
 &+\sum_{h=6}^{K}2^{-h-1}
 \left(d-\frac{2^d-d-1}{M_{h-1}}
           +\frac{2^{d+1}-d-3}{M_h}\right),\qquad d=h-5 .
\end{split}
\end{equation}
Here and below the normalising divisor for the whole tree is
\(2^{K+1}\).  There are \(2^{K-h}\) positions of height \(h\).
The second line sums the ordinary top charges of
Lemma~\ref{lem:global-regroup}, now counted by the merge that
originates the visit.

For completeness, consider one height-\(h\) merge and its winning
path down to the height-five boundary.  Its root direction is new.
At depth \(1\leq i<d\) the probability of a retained direction on
this path is \(p_i=(2^i-1)/M_{h-1}\).  To see this, count a node's
formation as its first \(L\).  A final \(H\) retains every direction
on the selected path to the boundary.  After a final \(L\) at
height \(j\) the direction is retained with probability \(1/M_j\).
On retention the chosen child ended in \(H\).  Otherwise both child
histories end in \(L\).  Indeed a run retaining a direction visits
only that side until an \(L\) is passed there, and the other side
last received \(L\), possibly just at formation.  The new direction
is then fair independently of the two internal histories.  Applying
the word recursion conditional on the letters arriving from above
gives \(p_1=1/M_{h-1}\) and
\(p_i=p_{i-1}+(1-p_{i-1})/M_{h-i}\), proving the formula.

The fresh key exceeds the old path key at depth \(i\) with probability
\((2^i-1)/M_h\).  This follows from the same recursion starting at
\(1/M_h\), since \(H\) continues as \(H\).  A test on ascent at
depth \(i-1\) occurs exactly on this event for \(2\leq i\leq d\).
Subtracting the retained directions at depths \(1,\ldots,d-1\)
from \(d\) and adding these ascent tests gives
\eqref{eq:global-base}.

\subsection{Pricing a change to a single pair}
\label{sec:global-price}

In this calculation index the two sides by \(0,1\), with the
candidate winner first.  Let \(A,B\) denote the two children after
a left win and exposure of the direction in \(A\).  Write
\(C_F(A,B;w)\) for the price when the common root starts in state
\(F=D,E_0,E_1\).  The inputs name the two original lower groups
in physical order.  In \(E_1\) exchange only their roots, so the
open side has index one.  The mark \(D\) here selects side zero.
For \(m=M_{k-1}\) define
\begin{equation}
\label{eq:global-diff}
 D_k(A,B;w)=1-C_D(A,B;w)
 +\frac{m-1}{2m-1}C_{E_0}(A,B;w)
 +\frac{m}{2m-1}C_{E_1}(A,B;w).
\end{equation}
The leading one pays for the extra comparison.  The two weights
follow from Lemma~\ref{lem:guard}, also after conditioning on the
marks used by the filters.  Define
\begin{equation}
\label{eq:global-two-prices}
\begin{aligned}
 F_{k,K}(A,B)&=\sum_w\pi_{k,K}(w)D_k(A,B;Lw),\\
 J_{k,K}(A,B)&=\sum_{w\ne\varnothing}\pi_{k,K}(w)D_k(A,B;w).
\end{aligned}
\end{equation}
The first price is for a designated formation conditional on the
left win.  The vacant saving \(1/M_k\) cancels from the three
terms.  The second is for an accepted first visit.  On an empty
word there is no comparison and completion agrees with the control.

\begin{lemma}[Marginal prices]
\label{lem:global-marginal}
For \(k\geq6\) each price in \eqref{eq:global-two-prices} is a
constant plus a function of \(A\) and a function of \(B\).
Both functions can be evaluated as signed sums of child-word prices
with total weight zero on each side.
\end{lemma}
\begin{proof}
Keep the physical sides fixed even when a direction changes.
For an ordinary top mark use the routing rule above, selecting the
known side for a directed mark.  Charge one if the direction had
to be exposed and one if the letter passed was \(H\).
In \(E_i\) send the letter to side \(i\).  Put \(n=M_k\),
\(q=(n-2)/n\) and \(s=q(1-i/m)\).  On input \(L\) use the following
signed transition table.  Each price in the last column is in
addition to the child's ordinary letter price.
\[
\begin{array}{c|c|c|c}
\text{Weight}&\text{Next mark}&\text{Letter}&\text{Top price}\\ \hline
 sm/(m-1)&D&L&0\\
 -s/(m-1)&D&H&0\\
 q-s&D&H&0\\
 1-q&E_i&H&1/2+i
\end{array}
\]
On input \(H\), send \(H\), keep \(E_i\) and charge \(1+i\).
The first two rows expand the conditional open fill using
\eqref{eq:local-open}.  In the third row the sibling comparison
replaces the omitted root comparison.  The last row and the high
case follow by subtracting the same omitted comparison in
Lemma~\ref{lem:guard}.

Recurse on the remaining word and the next mark.  On the receiving
side prepend the indicated letter to its resulting child word.
On the other side leave the child word unchanged.  The empty word
has zero top charge and passes empty words to both sides.  Completion
then contributes just the two child completions.  This recursion is
valid with a suffix because the signed identities hold for the
output measure as well as the immediate mean price.  Each marginal
has total weight one, so their combination in
\eqref{eq:global-diff} has weight zero.  This proves the lemma.
\end{proof}

In particular, if a child law was produced by a fixed visit prefix,
prepend that prefix when evaluating the signed sum.  Its own charge
cancels.  Mixtures of such prefixes are handled by linearity.
This is the calculation in \texttt{upper.py}.  The height-five
first-visit calculation in \texttt{adaptive\_exact.py} instead
uses the full two-child kernels of Section~\ref{sec:local-orders}.

\subsection{The masses and child laws}

Write \(x,y,z,t\) for the fractions of the height-five inventory
in \(X,Y,Z,T\), respectively.  Summing \(\mu_5\) on the specified
words gives
\[
\begin{aligned}
 x&=\frac{2176245913784}{141846978515625},&
 y&=\frac{379}{29295},\\
 z&=\frac{15877277258732}{1390100389453125},&
 t&=\frac{198292}{205065}.
\end{aligned}
\]
Write \(u=x-y+z\), \(w_5=t-x-z\).  The laws of
\(\mathcal L_5,\mathcal W_5\) are respectively
\[
 \frac{(x-y)\mu_5(\,\cdot\mid X)+z\mu_5(\,\cdot\mid Z)}{u},
 \qquad \mu_5(\,\cdot\mid T\setminus(X\cup Z)).
\]
Fractions at every height are relative to all blocks at that
height.  For two \(U\) inputs the ordinary vacant fill at height
\(k\) gives \(D\) with probability \(1/M_k\), sending \(H\) to
the winning side.  Otherwise it gives \(U\), sending \(L\).
On a child from \(\mathcal W_{k-1}\) the latter call yields \(D\)
precisely when it passes \(H\) down one more level.  The probability
is \(1/m\) for \(m=M_{k-1}\), and the output law on this event
agrees with the high law.  Indeed the child started in \(U\).
If it passes \(L\) it can return \(U\) or, at height five, \(Q\),
but cannot return \(D\).  Thus
\begin{equation}
\label{eq:global-pools}
 w_k=w_{k-1}\frac{M_k-1}{M_k}\frac{m-1}{m},
 \qquad q_6=y,\qquad q_k=\frac{w_{k-2}}{M_{k-1}}\quad(k=7,8).
\end{equation}
Here the right candidates at height \(k\) are produced by
merging \(\mathcal W_{k-2}\) at height \(k-1\), so their fractions
are \(q_7=w_5/127\) and \(q_8=w_6/255\).
The respective left supplies are \(x,u(126/127)\) and
\((u(126/127)-q_7)(254/255)\).  Each is strictly larger than the
corresponding \(q_k\).

For clarity we describe how to evaluate all the marginal laws in
these formulas.  For a distribution \(\nu\), write \(L\nu,H\nu\)
for the output laws alone.  For inputs of law \(\nu\) from the left
pool, conditional on a \(U\) output, each child marginal after a
fair orientation is
\((\nu+L\nu)/2\), including the previously visited child with weight one half.
The same holds after a proportional sample by full word or on
its remainder.  For a \(U\) output retained in \(\mathcal W_k\),
take \(\nu\) to be the law in \(\mathcal W_{k-1}\) and replace
this marginal by
\begin{equation}
\label{eq:global-w-marginal}
 \frac12\nu+\frac12\frac{mL\nu-H\nu}{m-1}.
\end{equation}
In both cases one child is untouched, and when the next direction
is exposed it is fair independently of which child received the
previous letter.  At a \(D\) output supplied as a right candidate
the winning side instead has law \(H\nu\) and the other has law
\(\nu\).  Consequently a calculation descending through these
pools needs only the indicated prefixes and the height-five laws.
In particular the right supply at height eight includes the
factor \(62/63\), and its height-six descendants use the
conditional marginal \eqref{eq:global-w-marginal}.

\begin{lemma}[Inventory limits]
\label{lem:global-inventory}
The stated active fractions and the frequencies of their displayed
words converge in probability to the finite-law calculations.
The averages needed in Lemma~\ref{lem:global-marginal} use the
marginals just described.
\end{lemma}
\begin{proof}
At each fixed height the alphabet is finite.  The sevens have
independent internal orders.  Thereafter condition on the comparison
history at a layer, immediately before the new pairs are processed.
All selected groups are disjoint below any as yet unused ancestor
keys.  Lemma~\ref{lem:local-shuffle} gives independent internal
extensions and free-key interleavings across the different pairs.
Thus the conditional variance of a type count is at most the number
of pairs.  Its conditional mean is the sum of the relevant pair
counts times the fixed transition probabilities.

Cumulative floors change a proportional sample by less than one per
word.  Consecutive pairing in sorted order has only boundedly many
pairs straddling word classes.  Product quotas have bounded residual
counts, so the unordered product becomes the product law after fair
orientation.  Dividing by layer size, these rules use continuous
operations at the limiting counts, with positive denominators
whenever a nonempty limiting class is sampled.  Vanishing classes
contribute vanishing mass.  Chebyshev's inequality and induction
through the fixed number of layers prove the convergence.  The
same argument applies to the bounded formation charges at the lower
layers.  A designated output is retired regardless of its labels.
The paired lists at heights six through eight may therefore be
correlated, since their effect on the price uses only the two
selected marginals.  For the ordinary active pairs the fresh direction
selects a random member.  The fill events above have probabilities
independent of its marks, giving the asserted marginal laws.
\end{proof}

A quantitative version for the counts used here will also be useful.
With \(N\) working blocks, the unnormalised means differ from their
planned values by \(O(1)\) and the variances are \(O(N)\).
Indeed these bounds hold for the initial sevens.  At a separated
minimum the wrong branch has probability \(O(1/N)\) by Chebyshev's
inequality and changes a count by at most \(O(N)\).  Separation
follows from the seven-key quota, the strict cut within code 18
and the unequal residual counts in
Proposition~\ref{prop:local-inventory}, and the strict supply
inequalities above.  A product quota with positive limiting
denominator fraction has bounded first derivatives and second
derivatives \(O(1/N)\) when the denominator is at least half its
planned value.  Taylor expansion there gives the mean bound and
the first derivative bound gives the variance estimate.  On the
complement use the same exceptional probability as above, bounding
both the count and its linear approximation by \(O(N)\).
Rounding changes only boundedly many copies.  Conditional variance
of the new merges adds \(O(N)\), giving the induction.  This
argument concerns the two separate selected marginals whenever the
lists are matched in sorted order.  It needs no mean error estimate
for the joint counts of such matches.

\subsection{The coefficient on perfect inputs}
\label{sec:global-coefficient}

For a designated pair at height \(k\), take \(A,B\) from the
selected left and right classes, respectively, exposing the direction
in \(A\) as on a left win.  Set
\begin{equation}
\label{eq:global-formation}
 f_{k,K}=\frac{q_k}{2^{k+1}}\,\mathbb E F_{k,K}(A,B).
\end{equation}
Indeed the fraction of designated merges is \(2q_k\), and the left
root wins with probability \(1/2\).  The two marginal laws suffice
by Lemma~\ref{lem:global-marginal}.

For height five sample a block from \(\mu_5\).  If reserved, expose
the winning child by a fair orientation and apply the filter of
Section~\ref{sec:global-policy}.  Let \(I_5\) indicate reservation
and acceptance.  With \(A,B\) in winning and losing order after
the prescribed exposures, put
\begin{equation}
\label{eq:global-first-five}
 j_{5,K}=\frac1{64}\mathbb E\bigl[I_5 J_{5,K}(A,B)\bigr],
\end{equation}
where a rejected term is zero.  This includes the probabilities
of both orientations and uses the joint law within the 63-key block.

For \(6\leq k\leq8\) condition on reservation and on a win by the
untouched child.  If \(\nu\) is the law of \(\mathcal W_{k-1}\),
the marginal for \(A\) is \(\nu\) with its direction exposed and
that for \(B\) is \(H\nu\).  Let \(I_k\)
indicate acceptance of the additional filter at height six and set
\(I_7=I_8=1\).  With \(m=M_{k-1}\) put
\begin{equation}
\label{eq:global-first}
 j_{k,K}=\frac{w_{k-1}}{2^{k+1}}\,
 \frac{M_k-1}{M_k}\,\frac1m\,\frac12\,
 \mathbb E\bigl[I_k J_{k,K}(A,B)\bigr].
\end{equation}
The two formation events are the low outcome at the new root
and the passage of \(H\) by the visited child.  The fresh direction
then selects the untouched child with probability \(1/2\).
At height six the product quota on \(\mathcal W_5\) gives independent
initial words after orienting the pair by which side was visited.
The conditional high transition acts on just that side.  Thus the
two classes inspected by the filter have product law.  At the next
two heights only their marginals enter, by
Lemma~\ref{lem:global-marginal}.  This gives the calculation in
\texttt{first.py}.  The hypothetical exposures for an empty word
do not change its charge in either first-visit formula.

\begin{proposition}[Perfect-input limit]
\label{prop:global-limit}
Let \(T_K\) count comparisons through completion on a uniform
permutation of \(M_K\) distinct keys.  Then
\begin{equation}
\label{eq:global-limit}
 \lim_{K\to\infty}\frac{\mathbb E T_K}{2^{K+1}}
 =\lim_{K\to\infty}\left(
 R_K+\sum_{k=6}^8 f_{k,K}+\sum_{k=5}^8 j_{k,K}\right)=:\rho .
\end{equation}
Every term on the right at finite \(K\) is a rational finite sum.
\end{proposition}
\begin{proof}
For a fixed block position of height \(j\), the merge at an
ancestor of height \(h>j\) reaches it with probability \(2^{j-h}\)
under ordinary ancestors.  This follows by symmetry of the routing
process, which reaches exactly one of the \(2^{h-j}\) positions.
The expected number of letters is therefore at most one.  For
\(5\leq j\leq8\) the cost of any one visit or completion is
bounded by a constant since the block size is fixed.  Hence the
potentials and all local price differences are bounded uniformly
in \(K\).

Apply Lemma~\ref{lem:global-regroup} to the actual inventories,
including the cost of adding each new flag.  By the cancellation
following that lemma, the ordinary part is given by the lower build
cost, the initial continuation prices and the ordinary charges in
\eqref{eq:global-base}.  The changes are exactly the local
differences averaged in \eqref{eq:global-formation}--\eqref{eq:global-first}.
Replacing the normalised inventories by their limits changes the
result by \(o(1)\).  Indeed there are only finitely many relevant
words of marks and layers, their bounded frequencies converge in
mean by Lemma~\ref{lem:global-inventory}, and the prices multiplying
them are uniformly bounded.  This proves equality of the two
expressions up to \(o(1)\) before taking the limits.

Finally couple successive ordinary continuations by keeping the
two old subtrees and adding a new ancestor.  The old visits are
unchanged and the new one appends a letter to the fixed block
with probability \(2^{j-h}\).  The expected change of its price,
including the changed completion, is bounded by a constant times
this probability.  The differences are summable in \(h\), as are
the ordinary charges in \eqref{eq:global-base}.  Thus the right
side converges.  At finite height all the shuffle probabilities,
limiting quotas and kernel entries are rational, proving the last
assertion.
\end{proof}
\section{A rational enclosure of the coefficient}
\label{sec:numerical}

We evaluate the ordinary part \eqref{eq:global-base} and the
changes in \eqref{eq:global-two-prices} separately.  The calculations
below use \(K=50\).  There are three sources of error before printing
the endpoints.  These are the height cutoff, the loss of mass in a
finite representation of the external words and the omission of small
signed coefficients in some of the child prices.  All other operations
on the finite laws are exact rational operations.

\subsection{Uniform bounds for visits and completion}

\begin{lemma}
\label{lem:num-cost}
For \(5\leq k\leq8\) one visit costs at most
\(V_k=22+2(k-5)\) comparisons, including any first-visit decision.
Completion costs at most \(51\cdot2^{k-5}<4M_k\).
\end{lemma}

\begin{proof}
Through height four, an ordinary or guarded visit at height \(j\)
costs at most \(2j+1\), and an admissible vacant fill at most \(2j\).
This holds for triples directly.  Ordinary descent adds at most
two tests, of which the root test is absent at a vacancy.
A guard makes a vacant call and then adds at most three tests, or
two with its own root vacant.  A \(Q\) makes a vacant call and adds
at most two.  This proves the bounds by induction.

At height five a \(Q\) first spends at most eight tests in a vacancy
and two at the top.  A possible immediate refill has a known
direction and a vacant root, so it costs at most nine more.
Other visits at this height cost at most eleven before any first-visit
decision.  Thus the unreserved bound is 19.  At each higher level
add at most two.  For a guard, its child has a vacant root, saving
one in the bound for a call with the root present.  Formally, the
bounds for a visit and an admissible vacancy at height five can be
taken as 19 and 18, and this one-test difference propagates by the
same induction.  The first-visit decision exposes at most two
directions and makes at most one further test.  The eligibility rules
exclude two such decisions on the same path.  Adding three proves
the visit bound.

For completion charge a pending child to its parent.  At height two
the ordered leaves of the pending triple require only one test.
At heights three, four and five the respective charges are at most
\(5,7,9\) by the vacant bounds.  Continuing recursively on the
updated children counts each position once.  A height-five block
therefore costs at most
\[
 8\cdot1+4\cdot5+2\cdot7+9=51.
\]
No pending \(G\) passes the height-five boundary and no unused
reservation needs a comparison at completion.
\end{proof}

\subsection{Height cutoff and discarded words}

Couple successive perfect heights by completing the two ordinary
subtree histories up to the time of the new root merge, deferring
final completion.  The merge at height \(h>k\) appends a letter to
a specified height-\(k\) position with probability \(2^{k-h}\).
Indeed, it visits one position and the ordinary routing law is
symmetric.  Earlier letters are unchanged.  This is an unconditional
hit probability for the ordinary continuation, averaged over its
earlier histories.  Summing for \(h>K\) gives \(2^{k-K}\).

In the ordinary part a new merge costs at most \(2(h-5)\) outside
the visited 63-key block.  The visit and the absolute change in
completion together cost at most \(22+51\).  Thus its total increment
has absolute value at most \(2h+4M_5\).  Summing the normalised charges
bounds the ordinary tail by
\begin{equation}
\label{eq:num-base-tail}
 T_R=\sum_{h>K}\frac{2h+4M_5}{2^{h+1}}
    =\frac{2(K+2)+4M_5}{2^{K+1}}.
\end{equation}
For a difference of two policies charge each for its possible
extra visit and change in completion.  In the first-visit case
also allow the extra test if the word was previously empty.

We construct a subprobability \(\widehat\pi_k\) of \(\pi_{k,K}\)
by the following integer version of the word recursion.  Set
\(G_*=2^{112}\) and give the empty word \(G_*\) units.  At each
height \(h=K,\ldots,k+1\) process each incoming word separately,
prepending \(L\) for formation.  From \(p\) units start each of the
two directions with \(\lfloor p/2\rfloor\) units.  Within this word
combine equal pairs of current direction and emitted prefix after
each letter.  For a pair carrying \(a\) units on an \(H\) step
keep all its units on the prescribed transition.  On an \(L\)
step give the high transition \(\lfloor a/M_h\rfloor\) units and
each of the two low transitions
\(\lfloor aM_{h-1}/M_h\rfloor\) units.  The emitted letter, if
any, uses the direction before the step.

After processing that incoming word, discard each output pair with
fewer than \(\lfloor G_*/10^{16}\rfloor\) units or with emitted
length exceeding nine.  Use length eight at the final step
\(h=k+1\).  Then forget the direction and combine equal words
over the incoming words.  At the end retain only words of weight
strictly greater than \(\lfloor G_*/10^d\rfloor\) units and divide
by \(G_*\).  The ordinary part uses \(d=14\), all changes use
\(d=13\).  Every exact transition is nonnegative.  Induction
therefore gives
\(0\leq\widehat\pi_k(w)\leq\pi_{k,K}(w)\) for every word.

With \(\epsilon_k=1-\sum_w\widehat\pi_k(w)\), the complete
integer deficits, including all rounding, are
\[
\begin{array}{rrrr}
\toprule
 k&d&\text{Words retained}&G_*\epsilon_k\\
\midrule
5&14&270& 7665583772318691064917\\
5&13&211&19332856664213846490325\\
6&13&172&15870668322334096112750\\
7&13&142& 9598981455230931084015\\
8&13&124& 8993434995845859352777\\
\bottomrule
\end{array}
\]
Always use the deficit for the indicated calculation.
Write \(\widehat R\) for \eqref{eq:global-base} with the retained
weights.  The charge \(B_{63}\) is included once in full.
Since visit and completion costs are nonnegative and the external
word has length at most \(K-5\), the limiting ordinary contribution
belongs to
\begin{equation}
\label{eq:num-base}
\left[\widehat R-T_R,\quad
\widehat R+T_R+\frac{\epsilon_5}{64}
       \bigl(4M_5+(K-5)V_5\bigr)\right].
\end{equation}

For each conditional price in \eqref{eq:global-two-prices} put
\(s=0\) for a formation and \(s=1\) for a first visit.  Before
any further approximation to the child prices, the two-sided
error allowance is
\begin{equation}
\label{eq:num-diff}
 E_{k,s}=\epsilon_k\bigl(1+4M_k+(K-k+1-s)V_k\bigr)
      +2^{k-K+1}\bigl(V_k+4M_k+s\bigr).
\end{equation}
For the first term both continuation charges lie in the same
nonnegative interval.  Their absolute difference is bounded by
its width.  The extra test costs one and a formation includes
one additional letter.  For a first visit the empty word has
zero change, so its retained weight still counts towards the
covered mass.  The second term is the coupling bound above, with
the factor two for the two policies.  These bounds apply to the
actual conditional costs before expansion into signed terms.

\subsection{Signed coefficients and normalisation}

Let \(d(w)\) be a finite signed word weight reaching a height-five
law \(S\) in Lemma~\ref{lem:global-marginal}.  Its sum is zero.
For a nonempty word \(a\), let \(a^-\) delete its final letter,
and write \(a\preceq w\) for the prefix relation.  Telescoping gives
\[
 \sum_w d(w) C(S,w)=
 \sum_{a\ne\varnothing}
 \left(\sum_{w\,\colon\,a\preceq w}d(w)\right)
 \bigl(C(S,a)-C(S,a^-)\bigr).
\]
The coefficient of the empty-word completion cancels.  Denote
the parenthesised coefficient by \(b_a\).  If
\(0<|b_a|<10^{-11}\), omit that term and add
\(274|b_a|\) to the error, since \(V_5+4M_5=274\).
For a linear combination of prices multiply each error by the
absolute value of its multiplier.  This uses the triangle
inequality even when different component laws have negative
weights.

We specify the order of combining terms, since it affects which
prefixes are omitted.  For each formation at heights six through
eight use the two signed child weights separately.  At height six
use the exposed \(X\) law and the \(Y\) law.  At the next two
heights descend through the relevant ordinary layers as in
\eqref{eq:global-w-marginal}.  Evaluate the left weight separately
on the \(X,Z\) laws and the right weight separately on the
\(T,X,Z\) laws.  Use respective multipliers
\[
 \left(\frac{x-y}{u},\frac{z}{u}\right),\qquad
 \left(\frac{t}{w_5},-\frac{x}{w_5},-\frac{z}{w_5}\right).
\]
The conditional price and its total error are then multiplied by
\(q_k/2^{k+1}\).

For the first visit at height five, evaluate the full kernels on
nonempty retained words, with no prefix omission.  The selected
mass, including the orientations but before the word is sampled, is
\(5277102221/1482773748750\).  Divide this mass by 64 to scale
the price and error.  For the first visit at height six apply the
prefix rule separately to each of the two accepted classes on each
side.  Sum over allowed class pairs with their product weights,
including the top charge and \eqref{eq:num-diff} in each pair.
For heights seven and eight first combine the two descending
weights into one signed weight on \(\mathcal W_5\) and then apply
the prefix rule.  At these three heights the multiplier before
any additional filter is
\[
 \frac{w_{k-1}}{2^{k+1}}
 \frac{M_k-1}{M_k}\frac{1}{M_{k-1}}\frac12
 =\frac{w_{k-1}}{M_k 2^{k+1}} .
\]
The equality uses \(M_k-1=2M_{k-1}\).

\subsection{Integer certificate}

Group the limits on the right of \eqref{eq:global-limit} as
\[
 \begin{aligned}
 R_\infty&=\lim_{K\to\infty} R_K,&
 J_5&=\lim_{K\to\infty} j_{5,K},\\
 F_+&=\lim_{K\to\infty}\sum_{k=6}^8 f_{k,K},&
 J_+&=\lim_{K\to\infty}\sum_{k=6}^8 j_{k,K}.
\end{aligned}
\]
Write \(c\) for a retained finite sum and \(e_-,e_+\) for the
two error allowances, so the corresponding limit lies between
\(c-e_-\) and \(c+e_+\).  In the ordinary row use
\eqref{eq:num-base}.  In each other row the error is symmetric.
Accumulate the rational contributions to a row before rounding.
For \(P=10^{19}\) form the integers
\[
 A=\lfloor Pc\rfloor,\qquad
 B_-=\lceil Pe_-\rceil,\qquad B_+=\lceil Pe_+\rceil .
\]
The intermediate values are
\[
\begin{array}{crrr}
\toprule
\text{Term}&A&B_-&B_+\\
\midrule
 R_\infty & 15190252181447340969 & 1580958 & 288082749 \\
 J_5 & -77245532640542 & 2582336 & 2582336 \\
 F_+ & -278747881121914 & 8905734 & 8905734 \\
 J_+ & -133128891154529 & 3206903 & 3206903 \\
\bottomrule
\end{array}
\]

These finite integer checks can be reproduced with
\texttt{audit\_numbers.py}.  Give the directory of the recurrences
as its first argument and use the second arguments
\texttt{base}, \texttt{adaptive}, \texttt{merges} and \texttt{first},
respectively.  This calculation uses the local kernels and the
signed marginal recursion.  It constructs its own integer word
weights, checks the deficits in the first table, and computes the
four rows without reading earlier numerical bounds.  The argument
\texttt{sum} checks the final integer addition.  The separate
\texttt{refine.py} calculation rounds directly from the rational
row intervals to fifteen places.

\begin{proposition}[Numerical enclosure]
\label{prop:num-enclosure}
The limiting mean comparison count per key of this algorithm satisfies
\[
 \boxed{1.518976305912613\leq\rho\leq1.518976305944523}.
\]
In particular \(\rho<1.518977\).
\end{proposition}

\begin{proof}
For each row the interval
\(P^{-1}[A-B_-,A+1+B_+]\) contains its contribution, including
all discarded terms.  To obtain bounds in units of \(10^{-15}\),
divide the two integer numerators by \(10^4\), rounding the lower
one down and the upper one up, also for negative values.  This gives
\[
\begin{array}{crr}
\toprule
\text{Term}&\text{Lower numerator}&\text{Upper numerator}\\
\midrule
 R_\infty & 1519025218144576 & 1519025218173543\\
 J_5 & -7724553523 & -7724553005\\
 F_+ & -27874789003 & -27874787221\\
 J_+ & -13312889437 & -13312888794\\
\midrule
 \rho&1518976305912613 &1518976305944523\\
\bottomrule
\end{array}
\]
The final row follows by addition using \eqref{eq:global-limit}.
\end{proof}
\section{Consequences for arbitrary inputs}

\begin{proof}[Proof of Theorem~\ref{thm:app}]
Consider first \(2^{K+1}-1\) keys.  Apply
Section~\ref{sec:lower-construction} to the full collection of
bottom blocks, then the three layers in Section~\ref{sec:global-policy}.
Break ties between equal displayed codes by current position.
All selection and movement use information already available.
The local rules preserve the partial orders of the active groups,
and completion removes every outstanding vacancy.
Proposition~\ref{prop:global-limit} gives the limiting mean divided by
\(2^{K+1}\).  Normalization by \(2^{K+1}-1\) gives the same limit.
Proposition~\ref{prop:num-enclosure} places it in the stated interval.

Now run this procedure separately on the maximal perfect subtrees
and apply Lemma~\ref{lem:all}.  This proves the assertion on the full
sequence.  Since \(C(n)\le\mathbb E T(n)\), we have
\(\gamma\le\rho\).  Alternatively, choose a fixed \(k\) large enough
that the mean on \(N_k\) keys plus \(2(k+2)\), divided by \(2^k\), is
less than \(1.518977\).  This is possible by the strict numerical
margin.  Lemma~\ref{lem:joins} gives the claimed additive-constant
bound using that one size.
\end{proof}

The two constructions serve different purposes.  The first needs
no estimate of how quickly the block frequencies converge.  For
the second, the existence proof does not give a practical choice
of \(k\).  In particular the height \(50\) in Section~\ref{sec:numerical}
truncates an ordinary continuation of the limiting populations.
It is not a certificate that the finite program on \(2^{51}-1\) keys
has already reached the limiting inventories.

The comparison model allows a large fixed amount of bookkeeping.
All blocks being regrouped have bounded size, so a finite table can
index their possible codes.  The analysis gives no advantage in
elapsed time over simpler heap builders.  By Long's convergence
theorem~\cite[Theorem 1]{LongGap}, our \(\gamma\) equals the limit of
\(C(n)/n\) over all sizes, denoted by \(a\) in that paper.
Theorem~\ref{thm:app} bounds this limit from above.  How close
\(\rho\) is to the optimum remains unknown.

\section{Code and formal verification}
\label{sec:verification}

The code for this paper is available at revision
\begin{center}
\small\href{https://github.com/nikat/ai-math-results/tree/dd4d4d49e1ec61ae05d8a7cb3c1536170724e114/results/binary-heaps}{\texttt{dd4d4d49e1ec61ae05d8a7cb3c1536170724e114}}
\end{center}
of the public collection, under
\texttt{results/binary-heaps}.  The Lean project uses version 4.37.1
and a pinned Mathlib revision.  Run \texttt{make check} for the Lean
build and short arithmetic checks, \texttt{make kernel} for module
replay, \texttt{make replay} for finite
tests, \texttt{make audit} for the integer tables, and
\texttt{make recompute} for the full rational calculation.  The
Python scripts use the standard library with assertions enabled.

\paragraph{Formal statements.}
All names below are in the namespace \texttt{HeapBounds}.
The model assigns input ranks by permutations of a finite type.
A valid program preserves the specified shape and input labels,
returns a heap on every permutation and compares only input labels
along each executed path.  Its mean is the sum of the path lengths
divided by the cardinality of the permutation type.
\texttt{optCost\_min} proves finite attainment.
\texttt{embed\_perfect\_eq} proves preservation of the exact mean
under fixed relabelling, and \texttt{lift\_all} implements the
incomplete-path estimate.  The declarations \texttt{binary\_heaps}
and \texttt{finite\_criterion} prove Theorem~\ref{thm:finite}, including
the strict witness test.  The proof uses the limsup and does not
require or formalize Long's converse for the full limit.
The seven-key module independently verifies the small program, the list of all \(5040\) permutations and the five
counts in \texttt{Seven.exactLaw}.  The Lean kernel checks these
declarations using at most propositional extensionality, classical
choice and quotient soundness.

\paragraph{Formal proof of Theorem~\ref{thm:app}.}
The declaration \texttt{adaptive\_heaps} proves both assertions
without hypotheses.  The declaration \texttt{adaptive\_coefficient}
identifies the attained limit with the limit of the eight concrete
price sequences.  Writing \(S_j\) for their sum at truncation
index \(j\), the proof also gives
\[
 \rho=S_0+\sum_{j\geq0}(S_{j+1}-S_j),\qquad
 |\rho-S_j|\leq (j+168)2^{-j}\quad(j\geq 50).
\]
The series converges absolutely.  The error bound applies to the
full price sums before clipping and rounding.  It gives no estimate
for the convergence of the inventories in a finite heap.

The formal witness uses a variant of the schedule in
Section~\ref{sec:global-policy}.  Fix orders on the finite state
alphabets.  At heights six through eight use product quotas for
the two selected classes and within each ordinary active pool.
For two selected lists of length \(m>0\), the quota for counts
\(a_i,b_j\) is \(\lfloor a_i b_j/m\rfloor\).  In a single pool of
size \(m>0\) use \(\lfloor a_i a_j/m\rfloor\) for \(i<j\) and
\(\lfloor a_i^2/(2m)\rfloor\) on the diagonal.  Residual copies
undergo ordinary merges whose outputs are ineligible for selection.
There are boundedly many residual copies per layer, since the
alphabets are fixed.  The Lean proof establishes the limiting
charges directly for these tables.

The formal argument conditions on the entire history of physical
outputs.  The permutations consistent with a history are exactly the
linear extensions of its residual forest.  Given the scheduled jobs,
the list of new marks has the product law used in computing each
charge and bounding the variance of each count.  The proof keeps
track of which child received a visit before normalizing the stored
marks.  It proves the two inventory updates, constructs a comparison
program with the resulting total mean and passes from perfect to
arbitrary sizes.  The kernel also checks the finite price reductions
and the four numerical enclosures.  The theorem concerns existence
in the comparison model.  It does not assert that the Python program
and the formal witness make identical comparisons.

\paragraph{Finite checks.}
In \texttt{experiments/average-case}, \texttt{complete.py}
implements the two size reductions.  It calls \texttt{builder.py}
on perfect components.  The latter also supports other sizes and
can rotate the completed list of working blocks before the ordinary
upper merges.  On perfect inputs a permutation of these blocks
preserves the sum of their ordinary continuation prices by
Lemma~\ref{lem:global-regroup}.  The orientation bits used for the
rotation come from comparisons of disjoint leaf pairs already
charged in building the triples.  Canonicalizing those pairs has
no effect on their marks or relative orders up to reflection.
No random rotation is required for the proof.

The symbolic test \texttt{audit\_local.py} checks \(96\,632\)
terminal paths across selected transition families and verifies the
two initial inventory rows.  It does not exhaust all nested completion
histories.  The numerical audit and the original recurrence share
the local kernels.  Their agreement tests the weight calculation
and the error accounting, while the kernel derivations rely on the
conditional-order argument above.

\paragraph{AI contributions.}
OpenAI ChatGPT and Codex did most of the research, including the
design and analysis of the algorithms, the Lean proofs, the numerical
checks and the writing, under the direction of Nikita Miropolskiy.

\end{document}